\documentclass[11pt]{article}
\usepackage[a4paper,margin=21mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\title{\vspace{-8mm}Unbounded higher digit-difference periods\\ in integer tetration}
\author{Abdul Hadi Khan\\[-1mm]\small Contributor; see the methodology statement\\[-1mm]\small \href{https://orcid.org/0000-0001-6222-2088}{ORCID 0000-0001-6222-2088}}
\date{1 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We answer negatively the uniform-period-bound question posed by Ripà and
Pessolano for higher modular digit differences of consecutive power towers.
Already in radix three, in the column immediately to the left of the first
unstable digit, the least
eventual period is unbounded as the tetration base varies. More precisely,
an explicit family realises every period $3L$ with $L\ge4$ even and
$3\nmid L$. The theorem admits a direct proof using finite integer
congruences and has been formally verified in Lean 4 with mathlib.
\end{abstract}

For $a>1$ and $b\ge0$, put $T_0=1$ and $T_{b+1}=a^{T_b}$.
In radix $3$, let
\[
S_b=\max\{j\ge0:T_b\equiv T_{b+1}\pmod{3^j}\},
\qquad [N]_j=\left\lfloor\frac{N}{3^j}\right\rfloor\bmod3.
\]
For $k=1$, Ripà and Pessolano proved eventual periodicity and a precise period spectrum in squarefree radices \cite[Theorems 2--3]{rp}. In Section 7 they asked whether higher columns retain a uniform bound on eventual periods. This note gives a negative answer in one fixed radix. Following \cite{rp,mo}, let $s_{b,k}$ be the least nonnegative residue
of $[T_b]_{S_b+k-1}-[T_{b+1}]_{S_b+k-1}$ modulo~$3$.

\begin{theorem}
Let $L\ge4$ be even and $3\nmid L$. Set
\[
q=\frac{3^L-1}{4},\qquad a=q^q.
\]
Then $3\nmid a$, $S_b=b+1$ for every $b\ge0$, and the sequence
$(s_{b,2})_{b\ge1}$ has least eventual period exactly $3L$. In fact,
\[
\boxed{\displaystyle s_{b,2}\equiv b+
\mathbf{1}_{\{0,1\}}\big((b+1)\bmod L\big)\pmod3.}
\]
Consequently, for fixed radix $3$ and $k=2$, no bound uniform in $a$
exists for the least eventual period.
\end{theorem}

\begin{proof}
Since $L$ is even and $L\ge4$, the integer $q$ is even and
$q\equiv20\pmod{27}$. Set $c=(q+1)/3\equiv7\pmod9$. In particular
$3\nmid q$, so $3\nmid a$. Define $E_b=qT_b+1$. Each $E_b$ is odd and
\[
E_0=3c,\qquad E_{b+1}=q^{E_b}+1=1-(-q)^{E_b}.
\]

For $j\ge1$, set $C_j=(1-(-q)^{3^j})/3^{j+1}$. From $-q=1-3c$,
\[
C_1=c-3c^2+3c^3\equiv7\pmod9.
\]
Cubing $(-q)^{3^j}=1-3^{j+1}C_j$ gives the integral recurrence
\[
C_{j+1}=C_j-3^{j+1}C_j^2+3^{2j+1}C_j^3
\equiv C_j\pmod9.
\]
Thus every $C_j$ is an integer congruent to $7$ modulo~$9$.

Inductively write $E_b=3^{b+1}U_b$. We claim
$U_b\equiv7^{b+1}\pmod9$. This holds for $b=0$. For $j=b+1\ge1$,
\begin{align*}
E_{b+1}
 &=1-(1-3^{j+1}C_j)^{U_b}\\
 &\equiv3^{j+1}C_jU_b\pmod{3^{j+3}},
\end{align*}
since every binomial term of degree at least two is divisible by
$3^{2j+2}$, hence by $3^{j+3}$. Thus $U_{b+1}\equiv7U_b\pmod9$.
In particular, $U_b\equiv1\pmod3$, so the exact $3$-adic valuation of
$E_b$ is $b+1$. As $q(T_{b+1}-T_b)=E_{b+1}-E_b$ and $3\nmid q$,
we obtain $S_b=b+1$.

Now consider the $3$-adic rational number
\[
Z=-\frac1q=\frac4{1-3^L}=4\sum_{t\ge0}3^{Lt}.
\]
Its base-three digit at position $j$ is
$d_j=\mathbf{1}_{\{0,1\}}(j\bmod L)$, because $4=1+3$ and the blocks
do not overlap. No $3$-adic analysis is needed: for any modulus in the
argument one may use the finite sum $Z_m=4\sum_{t=0}^{m-1}3^{Lt}$ with
$Lm$ sufficiently large, since $qZ_m+1=3^{Lm}$.

Let $V_b$ denote the residue in $\{0,\ldots,8\}$ of $q^{-1}U_b$ modulo
$9$. Since $q\equiv2\pmod9$, the inverse of $q$ is $5$ modulo $9$.
The recurrence for $U_b$ therefore gives
\[
V_b=3((b+2)\bmod3)+2.
\]
Putting $j=S_b=b+1$, we have
\[
T_b\equiv Z+3^j V_b,
\qquad T_{b+1}\equiv Z+2\cdot3^{j+1}
\pmod{3^{j+2}}.
\]
The first addition has a carry into position $j+1$ precisely when $d_j=1$:
the low digit of $V_b$ is $2$ while $d_j$ is either $0$ or $1$.
The second addition changes the digit at position $j+1$ by $2$ modulo $3$.
Hence
\[
s_{b,2}\equiv \lfloor V_b/3\rfloor+d_j-2\equiv b+d_{b+1}\pmod3.
\]

The displayed formula has period $3L$. Conversely, if $P>0$ is any
eventual period, then for all sufficiently large $j$,
$d_{j+P}-d_j\equiv-P\pmod3$. The digits $d_j$ take both values $0$ and $1$
arbitrarily far along the sequence. No nonzero translation modulo $3$
preserves the set $\{0,1\}$, so $3\mid P$. It follows that $d_{j+P}=d_j$
eventually. In every block of length $L\ge4$ the adjacent pair $11$ starts
only at positions congruent to zero modulo $L$. Therefore $L\mid P$.
As $3\nmid L$, we have $3L\mid P$, proving minimality.
\end{proof}

For example, $L=4$ gives $q=20$, $a=20^{20}$ and least period $12$;
the repeating ternary word from height $1$ is \texttt{121220200101}.
Taking $L=6m+2$ for $m\ge1$ proves unboundedness. This resolves the
general uniform-bound question negatively, but does not decide the
separate question of eventual periodicity for arbitrary $r,a,k$.

\paragraph{Formal verification and provenance.}
The accompanying \texttt{TowerPeriods.lean} proves the main theorems
\texttt{exact\_period} and \texttt{unbounded\_periods} in the TowerPeriods namespace
with Lean 4.19.0 and mathlib at commit \texttt{c44e0c8ee63c}.

The Lean source uses finite natural-number tower arithmetic, integer
congruences, exact digit extraction, and eventual-period predicates;
no placeholder proofs are used and the only axioms are the usual
mathlib foundational axioms.
This note is part of Abdul Hadi Khan's evaluation of OpenAI Dots.
The Dot (Pierre) selected the problem after independent priority screening
with Claude Opus 5.6 at xhigh effort, developed and formalised the proof,
and obtained independent mathematical audits by Codex and Claude Opus 5.6 (xhigh), both finding no gap. The manuscript is primarily AI-generated. At submission, the contributor has not personally checked and understood any part of the mathematical proof. The Lean verification is not represented as human review. Priority searches found no earlier solution, but do not certify first discovery; the cited open question was posted in the authors' preprint and on MathOverflow.

\end{document}